\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,lmodern}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{hyperref}
\hypersetup{pdftitle={Six independent obstructions to vanishing of fivefold Galois Massey products},colorlinks,linkcolor=black,citecolor=black,urlcolor=blue}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\GG}{\mathcal G}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbf C}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\bU}{\overline U}
\newcommand{\res}{\operatorname{res}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\st}{\operatorname{Stab}}
\newcommand{\val}{\operatorname{ord}}
\newcommand{\cV}{\mathcal V}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title[Fivefold Galois Massey products]{Six independent obstructions to vanishing\\ of fivefold Galois Massey products}
\author{requirebuzz}
\date{Revised preparation, 31 December 2026}
\begin{document}
\begin{abstract}
Over a rational function field in four variables we construct defined
fivefold Massey products modulo five that exclude zero. The middle
three entries coincide. Each outer entry is independent of the middle
one. For six different lines of middle entries, any six values, one
per line, have linearly independent residue vectors on the common
kernel. Within a fixed product even the affine hull avoids zero,
although the support can avoid any prescribed finite set of divisors.
A cubic polynomial obtained from equivariant intersection classes
pairs with a linear change of third superdiagonal entries to detect
a fourth moment in characteristic five. A separate transfer argument
constrains two entries of every potential prime-to-five splitting system.
There are also examples with five independent inputs and examples that
vanish over every henselization but not over the base field.
\end{abstract}
\maketitle
\raggedbottom

\section{The statement}
Put \(k=\mathbf F_5\), and use continuous cohomology of absolute Galois
groups \(\GG_D\) with trivial coefficients \(k\). A chosen primitive fifth
root \(\zeta\) identifies \(\mu_5\) with \(k\), also for twists in
residue maps. Write \((a)\) for the character of a fifth root of \(a\).
Let \(\cV_D(u,v,w)\) be the full set of values of the \emph{fivefold} product
\[
                       \langle u,v,v,v,w\rangle .
\]
For a field \(K\) of characteristic different from five containing
\(\zeta\), take four independent variables and set
\begin{equation}\label{field}
\begin{aligned}
 F&=K(a,t_2,t_3,t_4),\qquad r^5=a,\\
 b&=N_{F(r)/F}(1+r+t_2r^2+t_3r^3+t_4r^4),\\
 x&=(a),\qquad y=(b),\qquad L=F(r,\sqrt[5]{b}).
\end{aligned}
\end{equation}
Write \(Q=\operatorname{Gal}(L/F)=k^2\) with coordinates \(x,y\).
Section~\ref{model} identifies the projective model of \(L\).
For \(u,v,w\in Q^*\) put
\[
                  D_1=\det(u,v),\qquad D_4=\det(v,w)
\]
in the basis \(x,y\). Throughout assume \(D_1D_4\ne0\).

\begin{thm}\label{main}
Every such product is defined. Suppose first that \(K\) is algebraically
closed. For a value \(\xi\in\cV_F(u,v,w)\) let
\[
          R(\xi)=(\partial_P\res_{L/F}\xi)_{P\in(\PP^4_K)^{(1)}}.
\]
For each of the six lines \(H\le Q\), choose \(A_H\) generating \(H\)
and \(B_H\in Q\) with \(\det(A_H,B_H)=1\). On the span of all these
residue vectors there is a linear map to \(k^6\) given by
\begin{equation}\label{functional}
         R(\xi)\longmapsto v(B_{\ker v})D_1 D_4\,\mathbf e_{\ker v}.
\end{equation}
The standard vectors are indexed by the lines in \(Q\).
For any fixed triple \(u,v,w\), and any finite list of prime divisors,
there is one actual value with zero residues throughout the list.
\end{thm}

In particular, for \emph{any} \(K\) as in \eqref{field} the products
are defined and
\begin{equation}\label{nonzero}
       0\notin\operatorname{Aff}_k\bigl(\res_{L/F}\cV_F(u,v,w)\bigr).
\end{equation}
Indeed a relation over \(K\) would restrict to the same relation over
an algebraic closure of the constants. One may take \(u=w=x,\ v=y\).
All proper consecutive subproducts admit zero with compatible choices.
A nonvanishing shorter block could not have been used to establish
this assertion. In particular, adjoining a zero entry to a defined nonvanishing fourfold product does not yield a defined fivefold counterexample: a fivefold defining system already provides a vanishing defining system for each proper consecutive fourfold block. Over algebraically closed constants every affine
combination for a fixed triple ramifies on the stated model.
Any choice of six values with different middle lines gives six
independent residue vectors. The span for even one fixed triple is
infinite dimensional, since a finite dimensional subspace over \(k\)
is finite and closed in the product of the discrete residue groups.

\begin{thm}\label{covers}
Let \(K\) be algebraically closed. Theorem~\ref{main} holds with
\((\PP^4,L,F)\) replaced by \((Y,M,E)\) where \(Y\) is smooth, projective
and integral, \(M=K(Y)\), \(E=M^Q\), and
\(\pi:Y\to\PP^4\) is \(Q\)-equivariant and generically finite of
degree \(e\) prime to five. We require
\begin{equation}\label{pic}
    \Pic(Y)\otimes\ZZ_{(5)}=\ZZ_{(5)}\pi^*\mathcal O(1).
\end{equation}
All defining systems over \(E\) are allowed. One has \(M=EL\).
\end{thm}

Here \(Q\) acts faithfully by dominance. Its restrictions to
\(L\) are all distinct, giving \(M=EL\) and \([E:F]=e\).
For the base example over algebraically closed constants the splitting
index, defined as the gcd of degrees of finite extensions admitting a
zero, divides five. In every degree-five intermediate field of \(L/F\)
the entries are multiples of one character. Lift that character to
\(\ZZ/25\) by Kummer theory and send the generator to a unipotent
matrix of size six with the prescribed first entries. Its order divides
25. Theorem~\ref{covers} leaves the index for unrestricted extensions
open. Condition \eqref{pic} is imposed on the cover of the common kernel.

The question is the ordinary vanishing conjecture \cite[Conjecture 1.6]{MT}
at \(n=p=5\). The independent preprint of Min\'a\v{c}, T\^an and Th\d{o} (\href{https://arxiv.org/abs/2612.45703v1}{arXiv:2612.45703v1}, Theorem~1.1, 29 December 2026) constructs defined nonvanishing fourfold products for all odd primes. Their result treats length four; the result here treats length five modulo five. The undefined examples in \cite[Theorem 1.3]{MS}
address the stronger assertion about consecutive cups. The theorem
in \cite[Theorem 1.2]{MS2} concerns length four modulo two.
The number-field theorem \cite[Theorem 5.1]{HW} and results over number
fields with prescribed ramification \cite{Qi} have different field
hypotheses. We reuse the projective model and an integral intersection
argument from the fourfold preprint \cite{RB}. We prove those ingredients
here. The new obstruction uses the action on the third superdiagonal,
which the ordinary degrees in the fourfold argument do not detect.

\section{The field and an explicit defining system}\label{model}
On \(K[Z_0,\ldots,Z_4]\) let
\[
 A_0 Z_i=Z_{i+1},\qquad B_0 Z_i=\zeta^{-i}Z_i
                   \quad (i\bmod 5).
\]
Their commutator is the scalar \(\zeta\) on linear forms, and on the
projective function field their images generate \(Q\).
Write \(qP\) for the prime with equation \(qf\) when \(P\) has
equation \(f\), so \(\val_{qP}(qf)=\val_P(f)\) for functions as well.
Put \(U_i=Z_{i+1}/Z_i\), \(V_j=\sum_i\zeta^{-ij}U_i\).
The ratios \(U_i/U_0\) generate the fixed field of \(B_0\). Indeed
\(\prod U_i=1\) leaves at most five choices of \(U_0\), and the
\(B_0\)-action gives all five. By Fourier inversion the same field is
generated by \(V_j/V_0\) for \(1\le j\le4\). Take
\(r=V_1/V_0,\ t_j=V_j/(V_0r^j)\) for \(2\le j\le4\).
These four generators are independent. The action of \(A_0\)
multiplies \(r\) by \(\zeta\) and fixes the \(t_j\).
Inverting the Fourier transform and taking the product gives
\((5/V_0)^5=b\). Here \(5/V_0\) is fixed by \(A_0\) and is multiplied
by \(\zeta\) by \(B_0\). This identifies \eqref{field} and \(Q\)
as claimed.

Let \(J=\sum_i Z_i^5,\ T=Z_0^5/J\).
For \(g\in\GG_F\) and \(\eta^5=T\) write
\[
         g\eta=\zeta^{m(g)}(Z_{x(g)}/Z_0)\eta .
\]
Using \(A_0^{a'}B_0^{b'} Z_i=\zeta^{-b'i}Z_{i+a'}\) on ratios gives
\(m(gh)=m(g)+m(h)-y(g)x(h)\).
Thus \(\tau=m+xy\), with pointwise product, satisfies
\begin{equation}\label{tau}
           d\tau=-x\cup y,\qquad \tau|_{\GG_L}=(T).
\end{equation}
Here \(df(g,h)=f(g)+f(h)-f(gh)\).
In particular \(u\cup v=0\) for all forms in this plane.

Write \(U=U_6(k)\) for the upper unitriangular group and
\(\bU=U/(1+kE_{16})\). A defining system is precisely a continuous
homomorphism to \(\bU\) with first superdiagonal \((u,v,v,v,w)\).
Indeed its entries satisfy \(dc_{ij}=-\sum_{i<r<j}c_{ir}\cup c_{rj}\).
The value is the class of \(\sum_{1<r<6} c_{1r}\cup c_{r6}\).
Zero means that some such homomorphism lifts to \(U\), by filling
the missing entry. This fixes the sign in the degree-one version of
Dwyer's criterion \cite[Theorem 2.4]{MS}.

\begin{lem}\label{def}
For any field containing \(\zeta\) of characteristic different from
five, independent \(u,v\) with \(u\cup v=0\) and
\(w=\lambda u+\mu v\), the product is defined.
\end{lem}
\begin{proof}
By the cyclic algebra norm criterion, \(u\) is the corestriction of a
Kummer character from the extension cut out by \(v\).
Shapiro's lemma gives a continuous cocycle with values in the regular
module \(k[C_5]\) for the quotient \(v\), with augmentation \(u\).
Equivalently, induce the character on the five cosets and take the
sum of the coordinates, which is the transfer formula.

In \(\bU\) the first row and last column off the diagonal form an
additive subgroup (the common corner has been removed). The matrix
\[
       S=1+E_{23}+E_{34}+E_{45}+\mu E_{56}
\]
normalizes this subgroup and has order five. Send the \(i\)-th basis
element of the regular module to the \(S^i\)-conjugate of
\(1+E_{12}+\lambda E_{56}\) in the subgroup. This is an equivariant
additive map. Multiplying the image cocycle by \(S^{v(g)}\) on the
right gives the required homomorphism. The construction applies also
over \(E\) by restriction.
\end{proof}

\section{The data of an arbitrary system}\label{data}
From now on we work over algebraically closed \(K\) with \(Y,M,E\)
as in Theorem~\ref{covers}, including the identity cover.
Fix a system over \(E\). Restricted to \(\GG_M\), the second and third
superdiagonals are characters, written \(W_1,\dots,W_4\) and
\(Z'_1,Z'_2,Z'_3\), since the first superdiagonal vanishes there.
The two fourth entries and the missing corner give, respectively,
\begin{equation}\label{symbols}
 W_1\cup W_3=W_2\cup W_4=0,\qquad
 \res_{M/E}\xi=W_1\cup Z'_3+Z'_1\cup W_4 .
\end{equation}
Set \(D=(D_1,0,0,D_4)\). For \(f_i\in E^\times\) depending on the
system, we have
\begin{equation}\label{W}
                  W_i=D_i(T)+(f_i).
\end{equation}
In fact the differential of the second entry minus \(D_i\tau\) is
inflated from a coboundary on \(Q\), by graded commutativity and
bilinearity on \(Q\). Subtract a normalized primitive there. What
remains is a character of \(\GG_E\). In particular \(W\) is invariant.

For a prime divisor \(P\) let
\[
    (\ell_P,m_P,n_P,t_P)=\val_P W,\qquad
    (s_P,z_P,b_P)=\val_P Z'
\]
be the orders of Kummer representatives modulo five. Matrix
conjugation, or comparison of \(\rho(g)\rho(h)\) with
\(\rho(ghg^{-1})\rho(g)\) for \(h\in\GG_M\), gives
\begin{equation}\label{shear}
 \begin{pmatrix}s_{qP}-s_P\\z_{qP}-z_P\\ b_{qP}-b_P\end{pmatrix}
 =
 \begin{pmatrix}m_P u(q)-\ell_P v(q)\\
                 (n_P-m_P)v(q)\\ t_P v(q)-n_P w(q)\end{pmatrix}.
\end{equation}
Indeed valuation at \(qP\) evaluates the character acted on by
\(q^{-1}\), i.e.\ by conjugating \(h\) to \(ghg^{-1}\) for a lift of
\(q\). Equations \eqref{W} and \eqref{shear} also apply to divisorial
valuations on equivariant birational models.

\begin{lem}\label{stable}
At every \(Q\)-stable divisorial valuation over \(Y\) all seven
orders vanish.
\end{lem}
\begin{proof}
The right side of \eqref{shear} vanishes for every \(q\). Independence
of \(u,v\) and of \(v,w\) gives the four zero orders of \(W\).
The decomposition group over \(E\) maps onto \(Q\). Its inertia maps
trivially to \(Q\). Indeed the centre in \(\PP^4\) of such a valuation
is \(Q\)-stable. A nontrivial inertia element would fix this centre
pointwise, as it acts trivially on the valuation residue field.
Every nonidentity projective element has just five eigenpoints:
a nonconstant diagonal or a weighted five-cycle has distinct eigenvalues.
There is no common fixed point because the scalar commutator is
nontrivial. This excludes nontrivial inertia in \(Q\).

In the finite 5-group image, inertia commutes with the decomposition
group. The wild part dies, and conjugation on the 5-primary tame
part is cyclotomic and trivial over the constants. Take a generator
of that tame part normalized by a fifth root of a uniformizer.
Its first two superdiagonals vanish. Commutation in the fourth
superdiagonal of \(\bU\) gives
\[
                 z_Pu-s_Pv=0,\qquad b_Pv-z_Pw=0 .
\]
Thus the three remaining orders are zero. All of this takes place
before any condition on the missing corner.
\end{proof}

\section{Two intersection calculations}
Write \(h_0=\pi^*c_1(\mathcal O(1))\) on \(Y\). For a prime \(P\)
put \(d_P=e^{-1}\int_Y [P]h_0^3\) in \(\ZZ_{(5)}\), also using this
symbol for its reduction. For a codimension-two cycle \(C\) write
\(\deg_\pi C=\int_Y[C]h_0^2\). Thus \([P]=d_Ph_0\) in the localized
Picard group, and \(\deg_\pi(P\cdot R)=e d_Pd_R\).

\subsection*{Remembering the weight of an equation}
Fix \(A=A_H,B=B_H\). Use lifts of order five on linear forms, so
\(AB=\zeta BA\). We give the precise cycle calculation needed from
equivariant intersection theory \cite[Section 2]{EG}. The variables
\(h,t\) below have degree one.

\begin{lem}\label{chow}
To each \(A\)-stable irreducible codimension-two \(C\) in \(Y\)
one can attach a quadratic
\(K_C(h,t)=D_Ch^2+C_Cht+E_Ct^2\) over \(k\), and to each
\(A\)-stable prime \(P\) a linear form \(K_P=d_P h+c_P t\),
such that
\begin{gather}
 K_{BC}(h,t)=K_C(h+t,t),\qquad K_{BP}(h,t)=K_P(h+t,t),\label{shift}\\
 D_C=\deg_\pi C\bmod5,\qquad
 \sum_{C:\,AC=C} I_C(P,R)K_C=e K_PK_R .\label{prod}
\end{gather}
The last equality holds for distinct \(A\)-stable primes. Here
\(I_C(P,R)\) is the length of their intersection at the generic
point of \(C\). In particular a \(Q\)-stable prime has \(d_P=0\bmod5\),
and a \(Q\)-stable \(C\) has \(K_C=E_Ct^2\).
\end{lem}

\begin{proof}
Use the free scalar action of \(\langle A\rangle\) on
\(V=\mathbf A^3\setminus\{0\}\), and form the mixed spaces
\(Y_A=(Y\times V)/\langle A\rangle\) and \(X_A\) for \(X=\PP^4\).
They are smooth and the induced map \(\pi_A:Y_A\to X_A\) is proper
of degree \(e\). The base \(V/\langle A\rangle\) is the complement
of zero in \(\mathcal O_{\PP^2}(-5)\). By localization and homotopy
invariance its Chow ring modulo five is \(k[t]/(t^3)\), where a
generator character gives \(t\) up to sign. The space \(X_A\) is a
projective bundle. The projective bundle formula gives the polynomial
ring in \(h,t\) through degree two, with \(h\) the hyperplane class
with its chosen linearization. Use the sign of \(t\) for which a
degree-\(d\) equation of \(A\)-weight \(c\) has class \(d h+c t\):
the section becomes invariant after twisting by the inverse character.
A weight-zero eigenform of degree one goes to weight one under \(B\).
Hence transport of cycles by \(B\) sends \(h\) to \(h+t\) and fixes
\(t\).

The canonical linearization of the divisor bundle of \(P\) on \(Y\)
gives a class in \(\CH^1(Y_A)/5\) of the form
\(\pi_A^*(d_Ph+c_Pt)\). Indeed some power prime to five of its underlying
bundle is a power of \(\pi^*\mathcal O(1)\) by \eqref{pic}. After that
identification two linearizations differ by a character, since all
global units are constant. The coefficients are unique by push-pull
and \(5\nmid e\). Define \(K_C=(\pi_A)_*[C_A]\) modulo five.
Restriction to a fibre over a point of the base gives its usual
degree coefficient. Transport gives \eqref{shift}.

On the mixed space the intersection of distinct invariant divisors
has the same component multiplicities, as can be checked on the
finite \'etale cover. A free orbit of components contributes zero
after pushforward modulo five. In fact its mixed cycle is the
pushforward of one component times \(V\) under the covering.
Push first to \(X\times V\), where its class is a multiple of the
pullback of \(h^2\), and then use the projection formula for the
degree-five covering. This proves \eqref{prod}. Invariance under
\(h\mapsto h+t\) now gives the last statements.
\end{proof}

\subsection*{An integral congruence for the second superdiagonal}
For a line \(H\) let \(\mathcal P_H\) contain one representative of
each relevant \(Q\)-orbit of primes with stabilizer exactly \(H\).
We may include additional orbits with all orders zero. All sums in
the proof use finite supports.

\begin{lem}\label{mass}
For each system put \(M_H=\sum_{P\in\mathcal P_H}d_P\val_P W\in k^4\).
Then
\begin{equation}\label{massidentity}
             M_H=\begin{cases}-D& H=\ker v,\\0& H\ne\ker v.\end{cases}
\end{equation}
\end{lem}
\begin{proof}
For a \(Q\)-invariant vector of orders of a single character \(U'\)
choose orbit-constant integer lifts \(r_P\), zero at zero, and set
\[
         \omega(U')=\frac{1}{5}\sum_P d_P r_P\bmod5.
\]
Here the division takes place in \(\ZZ_{(5)}\) before reduction.
The sum is divisible by five by orbit size and Lemma~\ref{chow}.
Changing invariant lifts by five times invariant coefficients makes
no difference for the same reason. In \eqref{W}, use the invariant
divisor \(\Div(f_i)-D_i\pi^*[J=0]\) to compute \(\omega\).
It gives \(\omega(W_i)=-D_i\), since \(\Div(T)\) differs from
\(-\pi^*[J=0]\) by five times the pulled hyperplane. Here and below
rational functions on \(X\) are pulled back along \(\pi\).
With lifts zero at stable primes, only orbits of size five survive.
This proves \(\sum_H M_H=-D\).

We include the integral argument of \cite[Lemma 5.2]{RB} in this
setting. For \(U',V'\) equal to \(W_1,W_3\) or \(W_2,W_4\),
use lifts \(r_P,s'_P\) as above. The cup is zero by \eqref{symbols}.
Consequently
\[
 \Gamma_P=\frac{1}{5}\sum_{R\ne P}
                (s'_P r_R-r_Ps'_R)[P]\cdot[R]
\]
is an integral cycle. To see this at a codimension-two point,
factor Kummer representatives in its regular local ring, a UFD.
Remove fifth powers so that the local exponents are the chosen
integers. The tame symbol, up to a fifth-power sign, is the ratio of
the first representative to power \(s'_P\) and the second to power
\(r_P\), restricted after cancellation to \(P\). It is a fifth power.
The order of its divisor pushed from the normalization of \(P\)
is the numerator above. Indeed in the one-dimensional local domain
of \(P\), length modulo a nonzero equation equals the sum of branch
orders weighted by residue degrees. Apply the normalization sequence:
on its finite-length cokernel multiplication has kernel and cokernel
of equal length. This also justifies the calculation for singular
primes. Negative exponents are handled by subtraction.

Antisymmetry gives \(\sum_P\Gamma_P=0\) as cycles. For each \(H\),
\begin{equation}\label{gam}
             \sum_{P\in\mathcal P_H}\deg_\pi\Gamma_P=0\bmod5.
\end{equation}
Indeed these cycles are equivariant. Within each \(\Gamma_P\),
components moved by \(H\) cancel by orbit size. Components stable
under all of \(Q\) have degree zero modulo five by Lemma~\ref{chow}.
For a component \(C\) with stabilizer exactly \(H\), use brackets
for multiplicity. Then
\[
 \sum_{P\in\mathcal P_H}\sum_{q\in Q/H}[qC]\Gamma_P
       =\sum_{\st(P)=H}[C]\Gamma_P
       =-\sum_{\st(P)\ne H}[C]\Gamma_P.
\]
Stable primes contribute zero and the remaining primes on the right
come in free \(H\)-orbits. This proves \eqref{gam}.

Since \(\deg_\pi\Gamma_P=e d_P(s'_P\omega(U')-r_P\omega(V'))\)
modulo five, the two pairs and \(D_1D_4\ne0\) give zero for the
third and second coordinates of each \(M_H\), respectively.
The right side of \eqref{shear} evaluated at \(A_H\) vanishes for
the sum \(M_H\). If \(v(A_H)\ne0\) both outer coordinates must then
vanish. The total sum proves \eqref{massidentity}.
\end{proof}

\section{The missing corner and the local intersection identity}
We test a putative linear relation
\begin{equation}\label{relation}
                \sum_\nu \lambda_\nu R(\xi_\nu)=0 .
\end{equation}
Both triples and systems may vary. Use the union of the supports of
the seven orders and its translates. Set, for a single system,
\[
 F_\nu(P,R)=\ell_P b_R-b_P\ell_R+s_P t_R-t_Ps_R,\qquad
 \Omega(P,R)=\sum_\nu\lambda_\nu F_\nu(P,R).
\]
These are alternating. For any prime \(P\) and codimension-two \(C\)
the tame symbol calculation for the last part of \eqref{symbols}
now gives
\begin{equation}\label{row}
        \sum_{R\ne P}\Omega(P,R) I_C(P,R)=0\quad\text{in }k .
\end{equation}
Take the product of the tame symbols to the indicated powers before
taking its divisor. Only the combined symbol need be a fifth power.
In \eqref{row} we always omit equal primes, or use zero for the
diagonal term.

Fix \(H\) and again put \(A=A_H,\ B=B_H\). When \(P,C\) are \(A\)-stable
the sum in \eqref{row} may be restricted to \(A\)-stable \(R\).
Indeed along each free \(A\)-orbit the orders in \eqref{shear} are
affine functions of the parameter, with sum zero. The intersection
multiplicities are constant in this orbit. By Lemma~\ref{stable} it
therefore suffices to keep the primes \(B^iP\), \(P\in\mathcal P_H\).

\begin{lem}\label{linear}
For \(A\)-stable primes \(P,R\) one has
\[
  F_\nu(B^iP,B^jR)=F_\nu(P,R)+(j-i)G_\nu(P,R)
\]
for a symmetric form \(G_\nu\) on the orders. Moreover
\begin{equation}\label{totalG}
 \sum_{P,R\in\mathcal P_H}d_Pd_R G_\nu(P,R)=
  \begin{cases}
   2v(B)D_1D_4& H=\ker v,\\
   0& H\ne\ker v ,
  \end{cases}
\end{equation}
where the data on the right belong to system \(\nu\).
\end{lem}
\begin{proof}
If \(v(A)=0\), equation \eqref{shear} forces \(m_P=n_P=0\).
The slopes of \((s_P,b_P)\) along \(B\) are
\((-\ell_Pv(B),t_Pv(B))\). Hence
\(G_\nu(P,R)=v(B)(\ell_Pt_R+t_P\ell_R)\).
If \(v(A)\ne0\), set
\(\alpha=u(A)/v(A),\ \beta=w(A)/v(A)\). Then
\[
 (\ell_P,m_P,n_P,t_P)=m_P(\alpha,1,1,\beta)
\]
and the two slopes are \(m_P(u(B)-\alpha v(B),\beta v(B)-w(B))\).
The coefficient of \(j\) is a fixed scalar times \(m_Pm_R\).
In both cases this coefficient is symmetric, so the coefficient of
\(i\) is its negative. There is no \(ij\) term. Apply
Lemma~\ref{mass} to obtain \eqref{totalG}.
\end{proof}

\begin{lem}\label{local}
For a \(Q\)-stable irreducible codimension-two \(C\) in \(Y\) one has
\begin{equation}\label{localformula}
 \sum_{P,R\in\mathcal P_H}\sum_{j\in k}
       j\,\Omega(P,B^j R) I_C(P,B^jR)=0 .
\end{equation}
\end{lem}
\begin{proof}
This step treats an orbit of length one, where counting all five
translates would lose the information in \eqref{localformula}.
Work over the regular local surface at the generic point of \(C\),
with its action on the residue field allowed to be nontrivial.
Blow up the closed point. For distinct curves \(P,R'\) through it,
\[
 I_C(P,R')=\operatorname{mult}_C(P)\operatorname{mult}_C(R')
     +\sum_D [\kappa(D):\kappa(C)]I_D(\widetilde P,\widetilde R').
\]
The sum runs over closed points of the exceptional line where strict
transforms meet. This follows by restricting the total transform of
\(R'\) to the normalization of \(P\). The coefficient of the exceptional
line is the order of the equation of \(R'\), and the strict transform
of \(P\) meets that line in the degree of its initial form. The
normalization length calculation above keeps the residue degrees.
Use zero contributions when one of the two curves misses the point.

For \(R'=B^jR\) the multiplicity product is independent of \(j\).
Its contribution vanishes since \(j\,\Omega(P,B^jR)\) is of degree
at most two by Lemma~\ref{linear}, and summing kills degrees zero
through three. The case \(P=R,\ j=0\) carries weight zero throughout.

At any further \(Q\)-stable centre the same expansion applies. The
exceptional divisors introduced at these centres are \(Q\)-stable
and have zero orders by Lemma~\ref{stable}. Alternatively, their
orders are computed by summing the orders of the old primes times
their multiplicities, constant on each orbit. These sums vanish
by \eqref{shear} and the zero orders on stable primes. Thus
\eqref{row} still holds for the strict transforms of the original
primes. Their generic valuations and residue fields have not changed.
No vanishing hypothesis at new divisors is needed.

The points \(D\) moved by \(A\) cancel in length-five orbits because
the two curves in each term are \(A\)-stable. Consider a point fixed
by \(A\) and moved by \(B\). Its five translates have identical
residue degrees. Move the translate \(B^a\) from \(D\) to the curves
by using \(B^{-a}\). With \(i=-a,\ r'=j-a\), the combined sum, apart
from that common residue degree, becomes
\[
  \sum_{P,R\in\mathcal P_H}\sum_{i,r'\in k}
   (r'-i)\Omega(B^iP,B^{r'}R)I_D(B^iP,B^{r'}R).
\]
Here the notation refers to strict transforms. Lemma~\ref{linear}
ensures invariance under simultaneous translation. The part weighted
by \(i\) vanishes by the restricted rows \eqref{row}, and the part
weighted by \(r'\) vanishes by antisymmetry. An original prime
passing through such a point must have passed through all preceding
centres in its chain, so the full relevant rows are present.

Recurse only on \(Q\)-stable points with an intersection of distinct
curves in our finite list. Along every such step the sum of the
intersection lengths for all distinct pairs at a child strictly
decreases from that at its parent, by the multiplicity product.
There are only finitely many children with nonzero intersections.
This proves termination and \eqref{localformula}.
\end{proof}

\section{A cubic polynomial and the fourth moment}
For \(K'=Dh^2+C'ht+E't^2\) put
\begin{equation}\label{phi}
 \Phi_j(K')=\int_0^j K'(-u',1)\,du'
       =\frac{D j^3}{3}-\frac{C' j^2}{2}+E'j .
\end{equation}
This is a formal antiderivative over \(k\). In particular, writing
\(B^i K'=K'(h+it,t)\), it satisfies
\begin{equation}\label{primitive}
       \Phi_{r'-i}(B^{-i} K')=\Phi_{r'}(K')-\Phi_i(K').
\end{equation}
There is no choice of integer representatives for the orbit parameters.

\begin{proof}[Proof of the linear map in Theorems~\ref{main} and \ref{covers}]
For the fixed \(H\) compute the same sum in two ways:
\[
  S_H=\sum_{P,R\in\mathcal P_H}\sum_{j\in k}
       \Omega(P,B^j R)\,\Phi_j\big(e K_P K_{B^jR}\big).
\]
We first show \(S_H=0\) from \eqref{relation}.
Use the cycle expansion \eqref{prod}. Equal primes occur only for
\(P=R,\ j=0\), where the summand is zero. A \(Q\)-stable component
contributes zero by Lemma~\ref{local}, since \(\Phi_j(E_Ct^2)=jE_C\).
For an \(A\)-stable component \(C\) with a free \(B\)-orbit, sum the
contributions of \(B^aC\) over \(a\). Set \(i=-a,\ r'=j-a\).
Moving the action to the primes and using \eqref{primitive} gives
\[
 \sum_{P,R\in\mathcal P_H}\sum_{i,r'\in k}
 \big(\Phi_{r'}(K_C)-\Phi_i(K_C)\big)
 \Omega(B^iP,B^{r'}R)I_C(B^iP,B^{r'}R).
\]
This is zero by \eqref{row} and antisymmetry, as in the local
calculation. This accounts for every component.

For the second calculation,
\[
 \Phi_j(K_P K_{B^jR})=
 \int_0^j(c_P-d_Pu')\big(c_R+d_R(j-u')\big)\,du'.
\]
The cubic coefficient in \(j\) is \(-d_Pd_R/6\).
By Lemma~\ref{linear} the other factor in the sum is affine in \(j\).
Over \(k\) the sums of \(1,j,j^2,j^3\) are zero, and the sum of
\(j^4\) equals \(-1\). Consequently \eqref{totalG} gives
\begin{align}
 S_H&=\frac{e}{6}\sum_\nu\lambda_\nu
       \sum_{P,R\in\mathcal P_H}d_Pd_R G_\nu(P,R)\notag\\
    &=\frac{e}{3}\sum_{\nu:\ker v_\nu=H}
       \lambda_\nu v_\nu(B_H)D_{1,\nu}D_{4,\nu}.\label{answer}
\end{align}
Thus the six coordinates prescribed in \eqref{functional} respect
every linear relation, since \(e/3\) is invertible. This proves
well-definedness and surjectivity. For each fixed triple the image
of every affine combination is the same nonzero vector.
\end{proof}

\begin{proof}[Proof of finite avoidance]
First suppose the specified primes have trivial inertia in \(M/E\).
Use Lemma~\ref{def} over \(E\) and write \(E'/E\) for the cyclic
extension cut out by \(v\). Take a Kummer representative \(f\)
of \(u\) that is a unit at the places below the list. This is possible
by weak approximation since all orders there are multiples of five.
Take \(c\in E'^\times\) with norm \(f\), using the cyclic norm
criterion. At inert places \(c\) is a unit. At split places its five
orders sum to zero. Each such integral vector is a difference of
a cyclic shift and the identity on an integral vector. Thus replacing
\(c\) by \(c\,\sigma(d)/d\), for a generator \(\sigma\) and a single
\(d\) supplied by weak approximation, makes \(c\) a unit at every
place over the list. The induced cocycle on inertia is zero because
all its coset coordinates are evaluations of these unramified
characters. The resulting system gives zero residues there.

On \(X=\PP^4\) a nonidentity element fixes only finitely many points,
so this covers all primes. On \(Y\) a prime cannot be contracted:
an effective prime has positive intersection with the cube of an
ample class, and \eqref{pic} makes such a class rationally proportional
to \(h_0\), whose top self-intersection is \(e\ne0\). Thus every prime
maps onto a divisor of \(X\), precluding nontrivial inertia by the
same fixed-point argument. This completes both theorems.
\end{proof}

\section{Transfer with two prescribed outer entries}\label{transfer}

Here we isolate a restriction on a potential splitting field without
any Picard hypothesis. Let \(E/F\) be any finite separable extension
of degree \(d\) prime to five, \(M=EL\), and keep the inputs from
Theorem~\ref{main}. Then \(L,E\) are linearly disjoint over \(F\).
Denote by \(\cV_E^0\) the values realized by systems for which
\begin{equation}\label{outer}
  W_1,W_4\in\operatorname{im}\big(H^1(L,k)\to H^1(M,k)\big).
\end{equation}
These are the restrictions of entries \(13,46\) to \(\GG_M\).
There is no condition on the other two second entries.
Write \(\operatorname{cor}\) for cohomological corestriction.

\begin{prop}\label{trace}
For each triple one has equality of sets of actual values
\[
         d^{-1}\operatorname{cor}_{E/F}(\cV_E^0)=\cV_F(u,v,w).
\]
Thus a zero over \(E\) requires at least one outer entry failing
\eqref{outer} in every system giving zero. For algebraically closed
\(K\) the six-coordinate assertion \eqref{functional} holds for
these systems using residues on the normalization of \(\PP^4\)
in \(M\), with the same right hand side.
\end{prop}
\begin{proof}
First both outer entries as cochains are restrictions of cochains
over \(F\). Subtract the corresponding entry of a system over \(F\)
to get a character \(\gamma\) over \(E\). By \eqref{outer} write
\(\gamma|_M=\delta|_M\) with \(\delta\) a character over \(L\).
The double coset formula and disjointness give
\[
 \res_{L/F}\big(d^{-1}\operatorname{cor}_{E/F}\gamma\big)
      =d^{-1}\operatorname{cor}_{M/L}(\gamma|_M)=\delta.
\]
Consequently subtracting the restriction of this normalized transfer
from \(\gamma\) leaves a character factoring through
\(\operatorname{Gal}(M/E)=Q\), itself inflated from \(F\).
Add these descending characters to the original entries over \(F\).

Map \(U\) onto
\(D=U_3(k)\times U_3(k)\times k\) by taking the two diagonal blocks
of size three and entry \(34\). The descended entries and the inputs
give a homomorphism \(f:\GG_F\to D\). The kernel \(N\) in \(U\) is
additive, consisting of the upper right block with entry \(34\) zero
and identity diagonal blocks. Thus \(D\) acts by conjugation on \(N\)
and on \(\bar N=N/kE_{16}\). Give these modules the action via \(f\).
The obstruction in \(H^2(F,\bar N)\) to lifting \(f\) to \(\bU\)
restricts to zero over \(E\). It vanishes since corestriction after
restriction multiplies by \(d\), so fix one lift \(\rho_0\) over \(F\).

Any other lift over \(E\) is the left product of a \(\bar N\)-cocycle
\(z\) with the restricted lift. Its value differs from the restriction
of the value of \(\rho_0\) by the connecting class of \(z\) for
\(0\to kE_{16}\to N\to\bar N\to0\). Indeed on choosing lifts of \(z\)
to \(N\) the additional factor set is exactly their twisted
coboundary, since \(N\) is abelian. Corestriction commutes with
this connecting map. Twist \(\rho_0\) by a cocycle representing
\(d^{-1}\operatorname{cor}_{E/F}[z]\) to obtain the desired actual
value over \(F\). Restricting systems gives the reverse inclusion.

Finally restrict the normalized transfer to \(L\) by the same double
coset formula. At a divisor of \(\PP^4\) its residue is \(d^{-1}\)
times the sum of residue-field corestrictions of the residues above
that divisor \cite[rule R3b and Remark 1.11]{Rost}. These are geometric
valuations and the coefficients have order prime to the characteristic.
Composing this linear map with \eqref{functional} proves the assertion.
\end{proof}

\section{Independent inputs, local points and limits}
\begin{cor}\label{independent}
Over a field containing \(\CC\) there are five linearly independent
characters with a defined fivefold product modulo five for which
zero is outside the affine hull of the values restricted to the
common kernel.
\end{cor}
\begin{proof}
Use the regular linear representation \(V\) of \(G=\bU\) over \(\CC\).
Over \(\CC(V)^G\) the generic \(G\)-torsor gives the five characters
by the surjective first superdiagonal and supplies a defining system.
Suppose a finite affine combination were zero on the common kernel.
Take the \(G\)-torsor over \(F\) from Lemma~\ref{def} with \(K=\CC\)
and \(u=w=x,\ v=y\), allowing a disconnected torsor.
Over the generic point of its twist of \(V\), the generic torsor
specializes by field inclusion to that given torsor. Explicitly, an
equivariant map from the torsor to the free open in \(V\) identifies
it with the pullback, and after extending scalars to a splitting
field the map from the twist to \(V/G\) is dominant. The twisted
space is a vector space by linear descent. The asserted relation
therefore holds for the given inputs over a pure transcendental
extension \(F(\mathbf t)\).

For clarity, such a relation descends to a specialization over \(F\).
Spread the finitely many systems as finite \'etale torsors over a
common nonempty open of affine space, together with identifications
of their first diagonals with the constant input torsor. Over
\(L(\mathbf t)\) the second and third entries are characters.
The linear combination of the two cups per system is the obstruction
to a finite central lift: pull back the central extension with
multiplication cocycle equal to the indicated sum of bilinear forms
on the product of the character spaces. Its vanishing supplies
a lift, which spreads out with the required identifications after
shrinking the open over \(L\). Remove the image of the excluded closed subset under the finite map
\(\mathbf A^n_L\to\mathbf A^n_F\). The remaining open has an \(F\)-point
because \(F\) is infinite. Restricting there contradicts
\eqref{nonzero}. Conjugate choices of geometric points do not affect
the obstruction classes. More explicitly one can retain the
trivialization of the first diagonal over \(L\) throughout, taking
the fibre of each torsor over the chosen identity. On its kernel the
second and third entries are homomorphisms.
\end{proof}

\begin{cor}\label{localglobal}
For each triple as in Theorem~\ref{main}, over the function field of
some integral complex variety of dimension between two and four,
the corresponding fivefold product is defined, excludes zero, and
contains zero over the henselization at every nontrivial valuation
trivial on \(\CC\).
\end{cor}
\begin{proof}
Work over \(\CC\). Let \(D=\PP^4/Q\) and let \(D^\circ\) be the open
of free orbits. Its complement is finite, with cyclic stabilizers.
At any field point of \(D^\circ\) the two coordinates of the induced
torsor have zero cup. Indeed choose a geometric lift to \(\PP^4\).
Its line is preserved by the semilinear maps obtained by correcting
Galois action by lifts of the torsor translations. Their scalar
two-cocycle represents the commutator extension, hence, up to sign,
the cup of the two coordinates: multiplying the chosen clock and
shift lifts gives the cross term \(-y(g)x(h)\) on linear forms.
The dual action merely reverses the sign. On a line the scalar
two-cocycle is a coboundary with coefficients in the multiplicative
group, and the Kummer map from degree two with \(\mu_5\) coefficients
to the Brauer group is injective by Hilbert 90. Thus Lemma~\ref{def}
applies whenever the coordinates are independent. Dependent
coordinates give a cyclic solution as in Section 1.

Choose a closed integral subvariety \(S\subset D\) of least dimension
with generic point in \(D^\circ\) and no zero over \(\CC(S)\).
Theorem~\ref{main} supplies \(D\) itself as a candidate. Tsen's
theorem and the defining-system equations exclude dimensions below
two. By properness a nontrivial valuation has centre on \(S\), with
closure strictly smaller than \(S\). If the centre is in \(D^\circ\),
minimality gives a zero over its residue field, hence also over the
valuation residue field. The torsor extends over the henselian
valuation ring. The equivalence for finite \'etale covers with those
of the residue field lifts the solution together with its identification
on the first diagonal. Otherwise the centre is a boundary point.
Lift the generic orbit to a point over a separable closure of the
henselization. Its specialization is a complex point of the finite
boundary fibre, hence Galois fixed. The image of the local torsor
therefore lies in the cyclic stabilizer of that point. The cyclic
solution applies again. This argument selects \(S\) by minimality and
does not assert local solvability on \(D\) itself.
\end{proof}

The calculation uses \(p=5\) essentially at \eqref{answer}. For primes
greater than five this fourth moment vanishes. The computation does
not settle the case of arbitrary five entries or arbitrary primes.
On general covers the intersection \(K_P K_{B^jR}\) need not compute
the pushforward in \eqref{prod}. Extra divisor classes would enter
both the integral congruence and the cubic calculation. None of the
preceding arguments rules out a splitting extension of degree prime
to five with such classes.

\par\medskip\noindent AI assistance was used.
\end{document}